\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Short linear cycles of consecutive lengths},pdfauthor={Lusheng Fang and Guorong Gao},pdfkeywords={linear hypergraph, consecutive cycle lengths, odd cycle, linear Turan number}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}
\newtheorem{claim}{Claim}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\exL}{\operatorname{ex}_{\mathrm L}}
\newcommand{\wt}{\operatorname{w}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}

\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\title{\bfseries Short linear cycles of consecutive lengths}
\author{Lusheng Fang$^{a}$\thanks{E-mail address: \texttt{lsfang@mnnu.edu.cn}.}
\quad and\quad Guorong Gao$^{b}$\thanks{E-mail address: \texttt{grgao@fzu.edu.cn}.}\\[5pt]
\small $^{a}$School of Mathematics and Statistics, Minnan Normal University,\\[-1pt]
\small Zhangzhou, Fujian, China\\[2pt]
\small $^{b}$Center for Discrete Mathematics and Theoretical Computer Science,\\[-1pt]
\small Fuzhou University, Fuzhou, Fujian, China}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A hypergraph is linear if any two distinct edges meet in at most one vertex.
Jiang, Ma, and Yepremyan asked how short the first cycle in a sequence of linear cycles of consecutive lengths can be.
Let $r\ge3$, $k\ge2$ and $C_r=10^{10}r^8$.
We prove that every $n$-vertex linear $r$-uniform hypergraph of average degree $d>C_r k$ contains linear cycles of $2k$ consecutive lengths.
The first length $\ell$ is odd and satisfies
$\ell\le 2\lceil\log n/\log(d/(C_r k))\rceil+1$.
Moreover, some pair of adjacent edges lies in at least $(500rk)^s$ cycles of length $\ell+s$ for each $0\le s<2k$.
Taking every second length gives the same bound for $k$ consecutive odd lengths. This answers two questions of Jiang, Ma, and Yepremyan.
As a consequence, the linear Tur\'an number of a linear cycle of length $2m+1$ is at most $10^{10}r^7m n^{1+1/m}$ for $m\ge2$.
The linear dependence on $m$ is best possible for a bound uniform in $m$ and $n$.
\end{abstract}


\section{Introduction}

An \emph{$r$-uniform hypergraph}, or \emph{$r$-graph}, $H$ consists of a finite vertex set $V(H)$ and a family $E(H)$ of $r$-element subsets of $V(H)$. Write $v(H)=|V(H)|$, $e(H)=|E(H)|$, and $d_H(x)$ for the number of edges containing $x$. Its average degree is $d(H)=re(H)/v(H)$. We call $H$ \emph{linear} if $|e\cap f|\le1$ for distinct $e,f\in E(H)$. Two edges are \emph{adjacent} if they meet.

The \emph{$r$-expansion} of a graph is obtained by adding $r-2$ new vertices to each edge, using disjoint sets of new vertices for different edges. We denote the $r$-expansion of a cycle of length $\ell\ge3$ by $C_\ell^r$ and call it a \emph{linear cycle}. Thus consecutive edges in the cyclic order meet in one vertex, the intersection vertices are distinct, and nonconsecutive edges are disjoint. In particular, three edges through one vertex do not form a linear triangle. We count cycles by their edge sets. Copies need not be induced. For an $r$-graph $F$, let $\exL(n,F)$ be the maximum number of edges in an $n$-vertex linear $r$-graph containing no copy of $F$.

\subsection{Background}

Erd\H{o}s asked whether every graph of minimum degree at least three contains two cycles whose lengths differ by one or two. Bondy and Vince~\cite{BV} answered this question affirmatively.

For longer sequences, bipartite graphs show why one should first ask for consecutive \emph{even} lengths. H\"aggkvist and Scott~\cite{HS} obtained a quadratic degree bound for this problem. Verstra\"ete~\cite{V} showed that average degree at least $8k$ suffices for $k$ consecutive even lengths. His result for bipartite graphs also bounds the first length in terms of the radius. A related problem asks for one prescribed length. For example, Bondy and Simonovits~\cite{BS} showed that $100mn^{1+1/m}$ edges in an $n$-vertex graph force a cycle of length $2m$ for $m\ge2$.

For hypergraphs, the answer depends on the definition of a cycle. From now on let $r\ge3$ and $k\ge2$. A \emph{Berge cycle} of length $\ell$ consists of distinct vertices $x_1,\ldots,x_\ell$ and distinct edges $e_1,\ldots,e_\ell$ such that $\{x_i,x_{i+1}\}\subseteq e_i$, with subscripts taken modulo $\ell$. Jiang and Ma~\cite[Theorems~1.4 and~5.2]{JM} proved that average degree at least $7r(k+1)$ forces Berge cycles of $k$ consecutive lengths in a linear $r$-graph. For $h\ge2$, they also showed that $18kn^{1+1/h}+42kn$ edges in an $n$-vertex linear triple system suffice to obtain such a sequence with first length at most $2h$. For a single prescribed length, F\"uredi and \"Ozkahya~\cite{FO} had proved that a linear triple system with no Berge cycle of length $2m+1$ has at most $2mn^{1+1/m}+9mn$ edges for $m\ge2$. Jiang and Ma also raised the corresponding problem for linear cycles~\cite[Section~6.2]{JM}.

Even in a linear host, the extra intersections allowed in a Berge cycle matter. For instance, start with $C_\ell^r$, where $r\ge3$ and $\ell\ge5$, and identify one expansion vertex of the first edge with one of the third. The resulting $r$-graph is linear and the original intersection vertices still give a Berge cycle. It has only $(r-1)\ell-1$ vertices, whereas $C_\ell^r$ requires $(r-1)\ell$.

For $d>Ck$ put
\[
 R_C=R_C(n,d,k)=\left\lceil\frac{\log n}{\log(d/(Ck))}\right\rceil.
\]
Here and below all logarithms are natural unless a base is indicated.
Jiang, Ma, and Yepremyan~\cite[Theorems~1.3 and~1.5]{JMY} proved that for $d$ at least a sufficiently large constant times $k$, an $n$-vertex linear $r$-graph of average degree $d$ contains
\begin{enumerate}[label=\rm(\roman*)]
\item linear cycles of $k$ consecutive even lengths, the first at most $2R_C$, and
\item linear cycles of $k$ consecutive integer lengths, the first at most $6R_C+6$.
\end{enumerate}
The constants in the degree and length bounds depend only on $r$ and may differ in (i) and (ii). Applying (ii) with $2k$ in place of $k$ and taking the odd terms gives $k$ consecutive odd lengths with first term at most $6R_{2C}+7$.

In Questions~5.1 and~5.2 of the published paper~\cite[p.~22]{JMY}, Jiang, Ma, and Yepremyan asked whether one can obtain $2R_C+1$ as the upper bound for the first length, both for consecutive integers and for consecutive odd integers.\footnote{We read the logarithmic term in the denominator of Question~5.1 as $\log(d/k)$, consistently with Theorem~1.5 and Question~5.2 of~\cite{JMY}. The formulations in the first preprint~\cite[p.~18]{JMYpre} allow the subtracted constant to depend on $k$ and omit the final $+1$.}
Lemma~4.10 of the first preprint~\cite{JMYpre} states an interval starting at an odd length when many edges meet a particular level in at least two vertices. The published version of that lemma~\cite{JMY} gives even lengths. The questions ask for a bound under an average degree assumption alone.

Why does the coefficient of $R_C$ matter? Consider $2m$ consecutive lengths when $R_C=m$. An interval starting as late as $6m+6$ can miss $2m+1$. If it starts by $2m+1$, it must contain $2m+1$, since its first term is at least three.

\newpage
\subsection{Main results}

We state the degree condition in terms of the desired upper bound $2R+1$ on the first length. The same pair of edges will work for the entire interval.

\begin{theorem}\label{thm:main}
Let $r\ge3$, $k\ge2$ and $R\ge2$ be integers. Let $H$ be an $n$-vertex linear $r$-graph with
\begin{equation}\label{eq:hyp}
 d(H)\ge 10^{10}r^8 k n^{1/R}.
\end{equation}
There are two adjacent edges $e,f$ of $H$ and an integer $a$ with $2\le a\le R$ such that, for each $s=0,1,\ldots,2k-1$, at least $(500rk)^s$ copies of $C_{2a+1+s}^r$ in $H$ contain both $e$ and $f$.
\end{theorem}

The proof of Theorem~1.5 in~\cite{JMY} already keeps a pair of adjacent edges fixed in its closing construction. Here we count the cycles through the pair while keeping the first length at most $2R+1$. Jiang and Yepremyan~\cite{JY} studied the total number of copies of a prescribed even linear cycle above its extremal threshold.

\begin{corollary}\label{cor:questions}
Let $r\ge3$, $k\ge2$ and $C_r=10^{10}r^8$. Every $n$-vertex linear $r$-graph of average degree $d>C_r k$ contains linear cycles of $2k$ consecutive lengths starting at an odd integer at most $2R_{C_r}+1$. In particular, both Questions~5.1 and~5.2 of~\cite{JMY} have affirmative answers.
\end{corollary}
\begin{proof}
The edges at a vertex are disjoint off that vertex, so $d\le(n-1)/(r-1)$. Hence $1<d/(C_r k)<n$ and $R=R_{C_r}\ge2$. By the definition of the ceiling, $R\log(d/(C_r k))\ge\log n$, which gives~\eqref{eq:hyp}. Apply Theorem~\ref{thm:main}. The first $k$ terms and the terms with $s=0,2,\ldots,2k-2$ give the two required sequences. In the notation of the questions one may take $c_1=2C_r$ and $c_2=\log C_r$.
\end{proof}

Collier-Cartaino, Graber, and Jiang~\cite[Theorem~6.3]{CGJ} proved that $\exL(n,C_{2m+1}^r)=O_{r,m}(n^{1+1/m})$ for fixed $m\ge2$. For $r=3$ and $m\in\{2,3,4,6\}$, the matching orders follow from work of Ergemlidze, Gy\H{o}ri, and Methuku~\cite[Corollary~4]{EGM}. Gao, Chang, and Sun~\cite{GCS} obtained the sharper estimate $\exL(n,C_5^3)=n^{3/2}/(3\sqrt3)+O(n)$.
For even cycles, Jiang, Ma, and Yepremyan~\cite[Corollary~1.4]{JMY} obtained an upper bound with coefficient linear in the half-length. The next corollary gives the odd case. We discuss both bounds in Section~\ref{sec:sharp}.

\begin{corollary}\label{cor:odd}
For all integers $r\ge3$, $m\ge2$ and $n\ge1$,
\[
 \exL(n,C_{2m+1}^r)\le 10^{10}r^7 m n^{1+1/m}.
\]
\end{corollary}
\begin{proof}
If $H$ has more edges than the stated bound, then $d(H)>10^{10}r^8m n^{1/m}$. Apply Theorem~\ref{thm:main} with $k=R=m$. Since $2\le a\le m$, the integer $s=2(m-a)$ belongs to $[0,2m-1]$, and $2a+1+s=2m+1$.
\end{proof}

\paragraph{Proof idea.}
Starting at a vertex of maximum degree, we grow levels as in Section~\ref{sec:levels}. When two new edges meet, we try to extend them and close the path through earlier levels (Section~\ref{sec:close}). Moving an endpoint may change the return length. In Section~\ref{sec:selection} we partition a level into nested classes so that we can add one edge at a time while keeping this length fixed. If the desired cycles do not occur, the degree sums grow too fast. Section~\ref{sec:growth} proves this growth estimate.

\newpage
\section{Reduction to growth of the levels}\label{sec:levels}

Suppose $H$ satisfies~\eqref{eq:hyp} but fails the conclusion of Theorem~\ref{thm:main}. We aim for a growth factor $g=100r^2n^{1/R}$ per level. By the minimum degree lemma of Collier-Cartaino, Graber, and Jiang~\cite[Lemma~3.6]{CGJ}, $H$ contains a nonempty subgraph $G$ with
\begin{equation}\label{eq:mindeg}
 D=\delta(G)\ge d(H)/r\ge 10^8r^5kg .
\end{equation}
Any cycles we find in $G$ are also cycles in $H$. Let $\Delta$ be the maximum degree of $G$. Give each vertex weight equal to its degree in $G$ and write $\wt(U)=\sum_{v\in U}d_G(v)$. Starting with a root of weight $\Delta$, we cannot grow by a factor $g$ for $R$ levels, since $g^R\Delta>n\Delta\ge\wt(V(G))$. We sometimes add two levels at once and obtain a factor $g^2$.

\subsection{Selected edges and supporting edges}

The construction follows the levelled linear quasi-trees of Collier-Cartaino, Graber, and Jiang~\cite[Section~5]{CGJ}. A \emph{linear path} is the expansion of a graph path. Its two endpoints are designated vertices of degree one in the first and last edges. We call the common vertex of successive edges their \emph{join}.

Start with one root and let $L_0=V_0$ consist of this vertex. At height $i$, $V_i$ is the set of all vertices used by the selected edges and the root. The set $L_i\subseteq V_i$ consists of the vertices from which the next edges may start. We call them principal vertices. Each \emph{candidate} edge $e$ of $G$ at height $i+1$ satisfies
\[
 e\cap V_i=\{x_e\},\qquad x_e\in L_i.
\]
We call $x_e$ the parent of $e$. The edges we select at height $i+1$ form a \emph{segment} of one of two kinds.

\begin{enumerate}[label=\rm(\roman*)]
\item In a \emph{star segment} the sets $P_e=e\setminus\{x_e\}$ are pairwise disjoint.
\item In a \emph{projected segment} a family $\cF$ of candidates supports the selected edges. Every $e\in\cF$ meets a set $Q$ outside $V_i$ in exactly one vertex $q_e$. The sets $P_e=e\setminus\{x_e,q_e\}$ are pairwise disjoint over all $e\in\cF$. We select a subfamily of $\cF$. The other edges can still be used to extend paths.
\end{enumerate}
In both cases $P_e$ is the \emph{private part} of $e$. Since $r\ge3$, we can choose one vertex of $P_e$ for each selected edge $e$. These vertices form $L_{i+1}$. Add the vertices of the selected edges to $V_i$ to obtain $V_{i+1}$. Each vertex of $L_{i+1}$ has a unique incoming edge and a unique parent in $L_i$. Repeatedly taking parents defines its ancestors. We may remove selected edges of the last segment and their principal vertices, keeping the support unchanged.

For any family of candidates meeting $Q$ once each, the \emph{projection} is the bipartite graph on $L_i,Q$ with edges $x_eq_e$. Linearity makes this graph simple. Write $E_{xq}$ for the hyperedge represented by $xq$. We use projections also for candidate families whose private parts may still intersect. A pair of projections is \emph{independent} if their left ends differ and their right ends differ.

We need extra room around the supporting edges when we close a path. For a projected segment at height $j$, let $S_j$ be the union of its supporting edges outside $L_{j-1}$. Set $S_j=\varnothing$ at the root and at star segments. We require that
\begin{equation}\label{eq:age}
 \text{a candidate at height $\ell$ avoids $S_j$ whenever $\ell>j+4k$.}
\end{equation}
Thus only the next $4k$ levels can interfere with this support. The reason for allowing these levels is that the support can have large weight when first chosen.

\subsection{The length of a return path}

In a rooted tree, group the vertices at depth $i$ by their ancestors at depth $i-t$, for $0\le t\le i$. As $t$ increases, groups merge and never split. The first $t$ at which two vertices lie in the same group is half their tree distance.

We use the same rule for other nested partitions. Let $\rho$ be a symmetric function on pairs of vertices with values in the nonnegative integers, with $\rho(x,y)=0$ exactly when $x=y$. It is an \emph{ultrametric} if $\rho(x,y)\le t$ defines an equivalence relation for every $t\ge0$. Its classes are the \emph{balls of radius $t$}. Any two balls of the same radius are equal or disjoint. In particular, if $\rho(z,y)=b>0$, we may move $y$ anywhere inside its radius-$b$ ball except into the radius-$(b-1)$ ball of $z$. The distance to $z$ then stays exactly $b$.

Following the proof of~\cite[Lemma~5.2]{CGJ}, we specify a \emph{direct path} for each pair of distinct $x,y\in L_i$. Take their incoming edges. If these meet, they form the path. Otherwise insert the direct path between their parents. We need the recursion also at the last level, which is outside the range stated in that lemma. Indeed, each incoming edge meets the earlier structure only at its parent and contains just one vertex of $L_i$. Hence the resulting path is linear and meets $L_i$ only in $x,y$. If $d_i(x,y)$ denotes half its length, then
\[
 d_i(x,y)=
 \begin{cases}
 1,&\text{if the incoming edges meet},\\
 1+d_{i-1}(u,v),&\text{otherwise, with parents }u,v .
 \end{cases}
\]
In particular $1\le d_i(x,y)\le i$. Put $d_i(x,x)=0$.

With only star segments, $d_i$ is the tree ultrametric above. A projected segment can change this. For example, projections $uc,vc,vd$ give three principal vertices for which the first two and last two have distance one, but the first and third have distance at least two.

If there is a projected segment, let $j\le i$ be the last height at which one occurs and put $h=i-j$. Denote the graph of its \emph{selected} projections by $A_j$. Give $x\in L_i$ the label $\lambda(x)=(u,c)$ of the projected edge leading to its ancestor in $L_j$, taking $x$ itself if $j=i$. Within each label, the last $h$ star segments give a tree ultrametric of diameter at most $h$. For distinct labels $(u,c)$ and $(v,d)$ the recursion gives
\begin{equation}\label{eq:distance}
 d_i(x,y)=h+1+\mathbf1_{\{c\ne d\}}d_{j-1}(u,v).
\end{equation}
Here $\mathbf1_{\{c\ne d\}}$ is one if $c\ne d$ and zero otherwise. The formula holds because the two incoming edges at height $j$ meet exactly when $u=v$ or $c=d$. With one coordinate fixed, all distinct labels are therefore at distance $h+1$. The tree classes within each label merge at this radius, so $d_i$ restricted to such a set is an ultrametric.

Two vertices are \emph{separated} if their labels differ in both coordinates. All other pairs are \emph{nonseparated}, including all pairs before the first projected segment. We require that in each connected component of $A_j$, the function $d_{j-1}$ be an ultrametric on its left vertices. This \emph{component condition} will let us use~\eqref{eq:distance} even when neither coordinate is fixed on the whole level.

\subsection{Extending two edges}

To obtain consecutive lengths, we add one edge at one end of a path and $s$ edges at the other. We want both new endpoints on the left of the projection. A walk of even length must therefore start on the left, and a walk of odd length must start on the right. The next definition also specifies how many choices we need and which vertices the walk must avoid.

\begin{definition}\label{def:extend}
Let $E=E_{xq}$ and $F=E_{yp}$ have independent projections in a family with left part $L_i$. For a function $\rho$ on pairs of left vertices we say that $E,F$ \emph{admit extensions for $\rho$} in this family if the following holds for every set $Z$ of at most $8rk$ forbidden vertices.
\begin{enumerate}[label=\rm(\roman*)]
\item After possibly interchanging $E,F$, choose one edge $E_{zq}$ at $q$ and fix $b=\rho(z,y)>0$.
\item For each $0\le s<2k$, there are at least $(500rk)^s$ ordered ways to continue from $F$ by $s$ edges of the family and end at a left vertex $y_s$ with $\rho(z,y_s)=b$. For $s=0$ use $y_0=y$. For $s>0$ follow a walk in the projection starting at $y$ for even $s$ and at $p$ for odd $s$.
\end{enumerate}
Expose $E,F$ first, then $E_{zq}$, then the $s$ edges of the walk. Each new edge after $F$ must meet the union of all preceding edges exactly at its prescribed join. It must also avoid $Z$ except possibly at that join. The order of $E,F$, the edge $E_{zq}$ and $b$ may depend on $Z$, but they are fixed for all $s$.
\end{definition}

In every projected segment at height $i+1$, we require that pairs of selected edges with independent projections and nonseparated parents admit extensions for $d_i$ in the support. Deleting selected edges in the last segment preserves both conditions, since the support stays unchanged.

\subsection{The growth lemma}

We record the height at the end of each step. A step adds either one
segment or two star segments. Thus every nonempty support $S_j$ occurs at a recorded height.

At a recorded height $i$ let $\cE_i$ be the family of edges $e$ of $G$
such that
\begin{equation}\label{eq:g-fresh}
 e\cap V_i=\{x\}\ \text{for some }x\in L_i,\qquad
 e\cap S_j=\varnothing\ \text{if }1\le j\le i\text{ and }i+2>j+4k .
\end{equation}
The term $i+2$ allows us to use these edges in either segment of a
two-level step. Record $w_i=\wt(L_i)$ and require
\begin{equation}\label{eq:g-inv}
 \begin{gathered}
 w_i\ge g^{i-j}w_j\quad\text{for every earlier recorded height }j,\\
 \wt(V_i)\le r w_i,\qquad \wt(S_i)\le g^{2k}w_i,\qquad
 |\cE_i|\ge w_i/8 .
 \end{gathered}
\end{equation}
If we later delete some selected edges of the last segment, we keep $w_i$ and $S_i$ unchanged. At height zero a single root $v$ satisfies~\eqref{eq:g-inv}, since $V_0=L_0=\{v\}$ and $|\cE_0|=w_0=d_G(v)$.

\begin{lemma}[Growth of the levels]\label{lem:growth}
Suppose the segment conditions hold and~\eqref{eq:g-inv} has held at each recording. Immediately after recording height $i<R$, before any further deletion, we can extend the construction to height $\ell=i+1$ or $i+2$ with the same properties. In the second case we may first discard some selected edges of the last segment, and both new segments are star segments.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:growth}]
Start at a vertex of degree $\Delta$ and apply the lemma until the first recorded height $\ell\ge R$. A step from $R-1$ may reach $R+1$, but it then uses only star segments. All tests for cycles are made at heights $i<R$. Since $w_0=\Delta$, we obtain
\[
 n\Delta\ge w_\ell\ge g^\ell\Delta\ge g^R\Delta
 =(100r^2)^R n\Delta>n\Delta ,
\]
a contradiction.
\end{proof}

\section{Closing a path through two adjacent edges}\label{sec:close}

We show how an intersection outside the selected structure restricts the parents of the two edges. This restriction will let us control the return length in Section~\ref{sec:selection}.

\begin{lemma}\label{lem:closing}
Let $i<R$ and let $E,F$ be two intersecting candidates at height $i+1$ with distinct parents $x,y$. Then $x,y$ are nonseparated. Moreover, if $E,F$ have independent projections, they cannot admit extensions for $d_i$ in a family of candidates.
\end{lemma}
\begin{proof}
We first count the cycles whenever we can extend the path. We then show how separated parents lead to such an extension.

\begin{claim}[The length and the number of cycles]\label{cl:count}
Start with $E,F$ and add $m$ edges on each side, obtaining a linear path. Put $u=i-m$. Suppose its outer edges have independent projections at height $u+1$, with their inward joins in their private parts. Suppose also that the path meets $V_u$ only at the two outer parents. If the outer edges admit extensions for $d_u$ avoiding the interior of the path, then the conclusion of Theorem~\ref{thm:main} holds.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:count}]
Add the fixed edge on one side and $s$ edges on the other as in Definition~\ref{def:extend}. The new endpoints $z,y_s$ are distinct vertices of $L_u$ because $b>0$. The inward joins are private, so both projected ends of each outer edge were free. Every added edge meets $V_u$ only at its left end. The direct path from $z$ to $y_s$ lies in $V_u$ and visits no other vertex of $L_u$. It therefore closes a linear cycle of length
\[
 (2+2m)+1+s+2b=2a+1+s,\qquad a=m+1+b .
\]
Here $b=d_u(z,y_s)$ is independent of $s$. Since $1\le b\le u=i-m$, we have $2\le a\le i+1\le R$.

For each $s$ we can recover the ordered extension from the edge set of the cycle. The edge set determines the cyclic order up to reversal, since each edge meets exactly its two neighbors. Start at the fixed adjacent pair and move towards the variable side. After the $m$ fixed edges on that side, the next $s$ edges recover the walk in order. Thus the $(500rk)^s$ choices give distinct cycles through $E,F$.
\end{proof}

If $E,F$ have independent projections, their common vertex belongs to both private parts. Claim~\ref{cl:count} with $m=0$ and $Z=\varnothing$ proves the second assertion. Figure~\ref{fig:close} illustrates this case.

\begin{claim}[Tracing separated parents]\label{cl:trace}
If $x,y$ are separated, the path in Claim~\ref{cl:count} can be constructed with $m\ge1$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:trace}]
Follow the two parent chains back to and including the most recent projected segment. Their edges at each intervening star segment are disjoint, since a common parent would give equal labels. At the projected segment the labels are independent and the private parts are disjoint.

At each height $\ell$ reached in this way the current path meets $V_\ell$ only at its two ends in $L_\ell$. This holds initially for $E,F$. The two disjoint incoming edges meet the path only at these ends and meet $V_{\ell-1}$ only at their own parents. Adding them preserves linearity and proves the same assertion one level earlier.

If the new parents are separated, repeat. Heights decrease, and no vertices are separated before the first projected segment. We stop with two selected edges at some height $u+1$ with independent projections and nonseparated parents. Their inward joins are their principal vertices. We have added $m=i-u$ edges on each side.

The two outer edges admit extensions in their support. Let $Z$ consist of the vertices of $S_{u+1}$ in the part of the path strictly above height $u+1$, including its original edges $E,F$. By~\eqref{eq:age} only the next $4k$ heights on each side can contribute, so $|Z|\le8rk$. That part of the path avoids $V_u$, and every supporting edge lies in $L_u\cup S_{u+1}$. Thus avoiding $Z$ suffices to avoid the interior of the path.
\end{proof}
Claims~\ref{cl:count} and~\ref{cl:trace} now rule out separated parents.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  vertex/.style={circle,fill=black,inner sep=1.25pt},
  projectededge/.style={line width=.85pt},back/.style={densely dashed,line width=.65pt}]
\foreach \s in {0,1,2}{
 \begin{scope}[xshift={\s*4.85cm}]
 \coordinate (v) at (0,1.18);
 \coordinate (x) at (-1.40,1.18);
 \coordinate (q) at (-.96,.22);
 \coordinate (y) at (.96,.22);
 \coordinate (p) at (1.40,1.18);
 \coordinate (z) at (-.96,-1.02);
 \filldraw[fill=black!10] (v)--(x)--(q)--cycle;
 \filldraw[fill=black!10] (v)--(p)--(y)--cycle;
 \node at (-.78,.85) {$E$};
 \node at (.78,.85) {$F$};
 \draw[projectededge] (q)--(z);
 \node[vertex,label=above:$x$] at (x) {};
 \node[vertex,label=above:$p$] at (p) {};
 \node[vertex,label=above:$v$] at (v) {};
 \node[vertex,label=left:$q$] at (q) {};
 \node[vertex,label=left:$z$] at (z) {};
 \node[vertex,label=left:$y$] at (y) {};
 \ifcase\s
   \draw[back] (z) .. controls (-.55,-1.73) and (.98,-1.24) .. (y);
 \or
   \coordinate (a) at (1.40,-1.02);
   \draw[projectededge] (p)--(a);
   \node[vertex,label=right:$y_1$] at (a) {};
   \draw[back] (z) .. controls (-.45,-1.60) and (.86,-1.60) .. (a);
 \or
   \coordinate (a) at (1.47,-.40);
   \coordinate (b) at (.96,-1.02);
   \draw[projectededge] (y)--(a)--(b);
   \node[vertex,label=right:$p_1$] at (a) {};
   \node[vertex,label=right:$y_2$] at (b) {};
   \draw[back] (z) .. controls (-.50,-1.60) and (.50,-1.60) .. (b);
 \fi
 \node at (0,-1.91) {$s=\s$};
 \end{scope}
}
\end{tikzpicture}
\caption{Closing the path when $m=0$. The shaded edges $E,F$ meet at $v$. Each solid segment outside them represents one hyperedge, with its other vertices suppressed. The dashed path from $z$ to $y_s$ has length $2b$ in all three drawings. For $s=0$ we have $y_0=y$.}
\label{fig:close}
\end{figure}

\section{Keeping the return length fixed}\label{sec:selection}

An extension must end at a fixed distance from a prescribed left vertex. We first work with a bipartite graph in which the left part has an ultrametric. We allow $T=1000rk$ choices per step to leave $500rk$ after exclusions. Processing large balls first will keep the cost independent of the number of radii.

\begin{lemma}[Selection by decreasing radius]\label{lem:peel}
Let $B$ be a simple bipartite graph with parts $X,Q$ and let $\rho$ be an integer ultrametric on $X$. There is a subgraph $B^*$ such that each omitted edge can be assigned to one of its ends, with at most $4T$ assignments to each vertex. For each $q$ of positive degree in $B^*$ there is a positive integer $t_q$ such that
\begin{enumerate}[label=\rm(\roman*)]
\item for every $y\in X$, more than $T$ neighbors $z$ of $q$ in $B$ satisfy $\rho(y,z)\ge t_q$,
\item there is a subgraph $B_{t_q}$ of $B$ containing all the retained edges at $q$, with minimum positive degree at least $2T$. In this graph, the neighbors of each right vertex lie in a ball of radius $t_q$. If any of them lies outside a given ball of radius $t_q-1$, at least $T$ of them do.
\end{enumerate}
\end{lemma}

\begin{proof}
Start with $B^*$ empty. Discard every right vertex of degree at most $2T$. For each remaining $q$, choose a ball of least radius $t_q$ containing all but at most $T$ of its original neighbors. Discard the edges from $q$ to the outside of this ball. A singleton cannot suffice, so $t_q\ge1$. Every ball of radius $t_q-1$ misses more than $T$ original neighbors, which proves (i).

Process the distinct values of $t_q$ in decreasing order. At radius $t$ all remaining right vertices have $t_q\le t$. Repeat the following operations until neither is possible.
\begin{enumerate}[label=\rm(\alph*)]
\item Delete any vertex of positive degree less than $2T$ with its incident edges.
\item If $t_q=t$, the current degree of $q$ is at least $2T$, and some ball of radius $t-1$ misses between $1$ and $T-1$ of its current neighbors, delete the edges to those neighbors.
\end{enumerate}
Save the current graph as $B_t$. Transfer all its edges at right vertices with $t_q=t$ to $B^*$ and remove these vertices before the next stage.

\begin{claim}[Choices at a saved stage]
In $B_t$, every right vertex with a neighbor outside a given ball of radius $t-1$ has at least $T$ such neighbors.
\end{claim}
If $t_q<t$, all neighbors of $q$ lie in a single ball of radius $t-1$. This ball is either equal to or disjoint from the given ball. In the second case all neighbors are outside, and there are at least $2T$ by (a). If $t_q=t$, rule (b) gives the assertion. This proves the claim. The initial balls and (a) give the rest of (ii).

\begin{claim}[Total cost of deletions]
At most $4T$ edges are assigned to any one vertex over all stages.
\end{claim}
Assign each deletion to the vertex at which it is made. A right vertex discarded initially receives at most $2T$ assignments. Any other right vertex receives at most $T$ from the initial restriction. Rule (b) costs less than $T$ and applies at most once, since afterwards all neighbors lie in one ball of radius $t-1$. Rule (a) costs less than $2T$ and removes the vertex permanently. Only (a) assigns edges to left vertices.
\end{proof}

\begin{lemma}[Extensions at fixed distance]\label{lem:walk}
Let the edges of $B$ represent hyperedges as in Section~\ref{sec:levels}. For every two independent edges $xq,yp$ of $B^*$ the corresponding hyperedges admit extensions with respect to $\rho$ in the original family.
\end{lemma}
\begin{proof}
Fix $Z$ with $|Z|\le8rk$ and write $E=E_{xq}$ and $F=E_{yp}$. Order them so that $t_q\ge t_p$. By Lemma~\ref{lem:peel}(i), choose a neighbor $z$ of $q$ in the original graph $B$ with $b=\rho(z,y)\ge t_q$ such that $E_{zq}$ avoids $Z\cup E\cup F$ off $q$. Indeed, linearity excludes at most one edge through $q$ for each other forbidden vertex, so fewer than $T$ choices are lost. Fix this edge for all $s$.

For $s>0$, start at $y$ for even $s$ and at $p$ for odd $s$. Take $s$ steps in $B_{t_p}$, ending on the left. All left vertices visited remain in the radius-$t_p$ ball of $y$ by Lemma~\ref{lem:peel}(ii), since each pair of successive left vertices has a common neighbor. For a start at $p$ we may use $y$ as its preceding neighbor because $yp\in B_{t_p}$.

If $b>t_p$, all vertices in this ball have distance $b$ from $z$. If $b=t_p$, stay outside the ball of radius $b-1$ about $z$ on every move to the left. The preceding left vertex is outside that ball, so Lemma~\ref{lem:peel}(ii) leaves at least $T$ choices. Every move to the right has at least $2T$ choices.

We must also avoid all vertices of $E,F,E_{zq}$ and earlier steps, as well as those in $Z$, except for the current join. As in the greedy path count in~\cite[Lemma~6.1]{JY}, linearity bounds the number of excluded edges by the number of forbidden vertices. The three initial edges and the earlier steps use at most $(2k+3)r$ vertices. This leaves at least
\[
 T-8rk-(2k+3)r\ge500rk
\]
choices, each introducing a new endpoint. Multiplication gives the required count. For $s=0$ the empty extension ends at $y$ and already has the required distance.
\end{proof}

\subsection{Applying the selection to a level}

Fix a construction of height $i<R$ and a family of candidate edges projected onto $X=L_i$ and $Q$. Write $B$ for its projection. We first arrange that a walk through $B$ can change only one coordinate of its labels.

\begin{lemma}[Fixing one coordinate]\label{lem:orientation}
We can keep at least half the edges of $B$ so that in every connected component the labels of the left vertices agree in one fixed coordinate. The choice of coordinate is the same for all components, but its value may vary. If there is no projected segment, we keep every edge.
\end{lemma}
\begin{proof}
Suppose there is a projected segment. Two edges at $q\in Q$ have distinct parents, so their labels share a coordinate by Lemma~\ref{lem:closing}. If two labels at $q$ differ in the second coordinate, every label there must share their first coordinate to agree with both. Otherwise all second coordinates agree.

Choose a common coordinate at each $q$. Of the two classes of right vertices so obtained, keep the one incident with more edges, breaking ties arbitrarily. Successive left vertices on a walk share a right neighbor. Hence the chosen coordinate is constant in each component.
\end{proof}

\begin{lemma}[Projection]\label{lem:project}
If there is an earlier projected segment, assume that the same coordinate is constant on the left vertices of each component of $B$, as in Lemma~\ref{lem:orientation}. We can select edges so that
\begin{enumerate}[label=\rm(\roman*)]
\item each discarded edge can be assigned to one of its ends, with at most $4T$ assignments per vertex,
\item the selected private parts are pairwise disjoint, and
\item any two selected edges with independent projections and nonseparated parents admit extensions for $d_i$ in the original family.
\end{enumerate}
If the original family already has disjoint private parts, it can thus support a projected segment formed by any subset of the selected edges.
\end{lemma}
\begin{proof}
We first choose the distance for Lemmas~\ref{lem:peel} and~\ref{lem:walk}. We then check that the edges they give have disjoint private parts.

\begin{claim}[A distance that controls the return path]\label{cl:metric}
We can split $B$ into vertex-disjoint subgraphs so that any two left vertices that are not separated lie in the same subgraph. In each subgraph there is an ultrametric $\rho$ on the left part with the following property. Fix two components of this subgraph, possibly equal. For left vertices $x,y$ in these respective components, $\rho(x,y)$ determines $d_i(x,y)$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:metric}]
If all segments are star segments, use $B$ itself with the tree ultrametric $d_i$. Otherwise, let $A_j$ be the graph of the last selected projections and put $h=i-j$. Group the vertices of $X$ according to the component of $A_j$ containing their labels. Labels that share a coordinate belong to the same component. Thus any two left vertices that are not separated belong to the same group. All neighbors of a given right vertex also lie in one group, so we can assign it to that group. We ignore isolated right vertices.

Fix a group. Write $\delta_1(u,v)=d_{j-1}(u,v)$ on the left part of this component of $A_j$, and $\delta_2(c,d)=\mathbf1_{\{c\ne d\}}$ on its right part. Both are ultrametrics by the component condition and the definition of $\delta_2$. For distinct labels the direct path formula~\eqref{eq:distance} reads
\[
 d_i(x,y)=h+1+\delta_1(u,v)\delta_2(c,d),
 \qquad \lambda(x)=(u,c),\quad\lambda(y)=(v,d).
\]
As $x,y$ vary in the prescribed components, one factor stays fixed. For example, if the first coordinate is constant in each component, then $u,v$ and hence $\delta_1(u,v)$ are fixed. Write $\xi$ for the other coordinate and $\delta$ for its distance. Put
\[
 \rho(x,y)=
 \begin{cases}
 d_i(x,y),&\lambda(x)=\lambda(y),\\
 h+1+\delta(\xi(x),\xi(y)),&\lambda(x)\ne\lambda(y).
 \end{cases}
\]
Up to radius $h$ the balls are the tree classes within each label. At radius $h+1$ we merge all labels with the same value of $\xi$. For $t>0$, the classes at radius $h+1+t$ are obtained by grouping the values of $\xi$ in balls of radius $t$ for $\delta$. These partitions are nested, so $\rho$ is an ultrametric.

If $\rho(x,y)\le h$, we have $d_i(x,y)=\rho(x,y)$. Otherwise the variable factor in the product above is $\rho(x,y)-h-1$. The other factor is fixed by the two components, so we know $d_i(x,y)$ in this case as well.
\end{proof}

Apply Lemma~\ref{lem:peel} in each subgraph. Vertex-disjointness gives (i).

\begin{claim}[Extensions and disjointness]\label{cl:disjoint}
The selected edges satisfy \textup{(ii)} and \textup{(iii)}.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:disjoint}]
Consider a pair as in (iii). Its two projections lie in the same subgraph by Claim~\ref{cl:metric}. Lemma~\ref{lem:walk} fixes $\rho(z,y_s)$ for all extensions. The vertex $z$ stays in the component of the first edge and $y_s$ stays in that of the second. Thus $d_i(z,y_s)$ is fixed as well. It is positive since $z\ne y_s$. This proves (iii).

If two selected private parts shared a vertex, linearity would force the projections to be independent. By Lemma~\ref{lem:closing}, their parents could not be separated. Now (iii) contradicts the second assertion of that lemma, proving (ii).
\end{proof}

Finally, if the original private parts are disjoint, we can use the original family as support. Property (iii) gives the required extensions. The component condition holds because $d_i$ is an ultrametric whenever one label coordinate is fixed, and on the whole level if there are only star segments.
\end{proof}

\section{Proof of the growth lemma}\label{sec:growth}

To prove Lemma~\ref{lem:growth}, we must raise the weight and leave enough edges for the next step. We first show how to sample edges once their private parts have enough weight. The remaining task is to find these edges and control their support.

\begin{proof}[Proof of Lemma~\ref{lem:growth}]
Let $X=L_i$. A step of one or two levels must multiply the weight
by $g$ or $g^2$, respectively. To allow for the loss when we select
principal vertices, we seek private parts of total weight at least
\[
 M_1=8r^2g w_i\qquad\text{or}\qquad M_2=8r^2g^2 w_i,
\]
respectively.
For $\tau\in\{1,2\}$ and $\ell=i+\tau$, the supports excluded in the definition of $\cE_\ell$
have total weight at most
\begin{equation}\label{eq:g-old}
 \sum_{1\le j\le\ell+1-4k}\wt(S_j)
 \le g^{2k}w_i\sum_{a\ge4k-3}g^{-a}
 \le 2g^{3-2k}w_i\le w_i .
\end{equation}
Indeed, for each nonempty support in the sum, $a=i-j\ge4k-3$
and $w_j\le g^{-a}w_i$. This is where the delay of $4k$ levels is used.

Consider a proposed last segment at height $\ell=i+\tau$ with pairwise
disjoint private parts $P_e$. Write $P=\sum_e\wt(P_e)$. Let $U$
be the union of the vertices already selected before this segment,
the supports in~\eqref{eq:g-old}, and the right part of the projection
if the segment is projected.

\begin{claim}[Choosing the principal vertices]\label{cl:g-sample}
If $P\ge M_\tau$ and $\wt(U)\le P/(8r^2)$, we can retain a subfamily
and choose its principal vertices so that
\[
 w_\ell\ge P/(8r^2)\ge g^\tau w_i,\qquad
 \wt(V_\ell)\le r w_\ell,\qquad |\cE_\ell|\ge w_\ell/8 .
\]
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:g-sample}]
Choose a vertex $v_e$ of maximum degree in each $P_e$ and put
$A=\sum_e d_G(v_e)\ge P/r$. Of the $A$ pairs $(v_e,f)$ with
$v_e\in f\in E(G)$, omit those with $f=e$ or $f\cap U\ne\varnothing$.
At most $A/D+r\wt(U)\le A/4$ pairs are omitted. Indeed, each $v_e$
has degree at least $D$, and an edge meeting $U$ accounts for at most
$r$ pairs.

Keep the proposed edges independently with probability $1/r$ and use
their vertices $v_e$ as principal vertices. For a remaining pair,
linearity gives $f\cap e=\{v_e\}$. Thus $f$ can meet at most $r-1$
other private parts. The probability of keeping $e$ and discarding
all edges with these other private parts is at least
\[
 r^{-1}(1-1/r)^{r-1}\ge 1/(3r).
\]
In this event $f$ belongs to $\cE_\ell$ and is counted only once,
since it meets the retained structure only at $v_e$. Let $N$ count
these successes and let $W$ be the weight of the kept principal vertices.
Then
\[
 \mathbb E(N-W/8)\ge \frac{3A/4}{3r}-\frac{A}{8r}
 =\frac{A}{8r}\ge\frac{P}{8r^2}.
\]
Choose an outcome attaining at least this value. Since $N\le W$,
we have $w_\ell=W\ge P/(8r^2)$ and $N\ge W/8$.
The retained private parts have weight at most $(r-1)W$ by the
choice of $v_e$. All other selected vertices belong to $U$, of
weight at most $W$.
\end{proof}

For each earlier recorded height $j$, the claim gives $w_\ell\ge g^{\ell-i}w_i\ge g^{\ell-j}w_j$. It remains to find a suitable family and bound its support.

If a subfamily of $\cE_i$ has pairwise disjoint sets $e\setminus X$
of total weight at least $M_1$, use it as a proposed star segment.
Here $\wt(U)\le(r+1)w_i\le M_1/(8r^2)$ by~\eqref{eq:g-old}.
Claim~\ref{cl:g-sample} completes the step, since $S_{i+1}$ is empty.
Henceforth assume that
\begin{equation}\label{eq:g-star}
 \sum_{e\in\mathcal A}\wt(e\setminus X)<M_1
 \quad\text{whenever }\mathcal A\subseteq\cE_i
 \text{ has pairwise disjoint sets }e\setminus X .
\end{equation}

The failure of the star construction gives a small set meeting all the candidate edges outside $X$. We use it as the right part of a projection.

\begin{claim}[Finding many projected edges]\label{cl:g-projection}
There are families $\cF^*\subseteq\cF\subseteq\cE_i$ with
$|\cF^*|\ge w_i/(100r)$ such that any subfamily of $\cF^*$ can be
selected with support $\cF$. Each edge of $\cF\setminus\cF^*$ can
be assigned to one of its projected ends, with at most $4T$
assignments per vertex.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:g-projection}]
We adapt the matching and projection argument of Collier-Cartaino, Graber, and Jiang~\cite[Lemma~6.1]{CGJ}. There the retained fraction depends on the height. Here we need a bound independent of $i$. Take a maximal family of
pairwise disjoint members of $\{e\setminus X:e\in\cE_i\}$ and let
$Q_0$ be their union. Every member meets $Q_0$ by maximality, and
\eqref{eq:g-star} gives $\wt(Q_0)<M_1$, so $|Q_0|\le M_1/D$.

To retain a fraction of order $1/r$, we change the sampling probability in~\cite[Lemma~3.2]{CGJ} from $1/2$ to $1/(r-1)$. Include each vertex of $Q_0$ in $Q$ independently with this probability.
For $e\in\cE_i$ put $a=|e\cap Q_0|$. Then $1\le a\le r-1$ and
\[
 \Pr(|e\cap Q|=1)
 =\frac{a}{r-1}\left(1-\frac1{r-1}\right)^{a-1}
 \ge\frac1{3r}.
\]
Here and in Claim~\ref{cl:g-sample} we used
$(1-1/u)^{u-1}>1/3$ for $u\ge2$, which follows from
$(1+1/(u-1))^{u-1}\le\exp(1)$.
Some choice of $Q$ therefore gives at least $w_i/(24r)$ edges
meeting $Q$ once. Their projections onto $X,Q$ are distinct by
linearity. Lemma~\ref{lem:orientation} leaves at least $w_i/(48r)$
edges. If a projected segment has already occurred, the same coordinate is now constant in each component.

Apply Lemma~\ref{lem:project} to obtain $\cF$ with disjoint private
parts. Apply it again to $\cF$ to
obtain $\cF^*$ with the stated assignments. This second application
ensures that the extensions use only edges of the support $\cF$.
Since $|X|\le w_i/D$ and $|Q|\le M_1/D$, the total loss is at most
\[
 8T(|X|+|Q|)\le \frac{8T(1+8r^2g)}D w_i
 \le\frac{80Tr^2g}D w_i\le\frac{w_i}{100r},
\]
by~\eqref{eq:mindeg} and $T=1000rk$. Since $1/48-1/100>1/100$, the required size follows.
\end{proof}

We use the assignments in Claim~\ref{cl:g-projection} to bound the weight of the edges kept only for extensions.

Discard isolated vertices of $Q$ in the projection of $\cF$.
For each $q\in Q$ choose one edge $b_q\in\cF$ containing $q$. These edges have disjoint sets outside
$X$, so by~\eqref{eq:g-star}
\begin{equation}\label{eq:g-first}
 \wt(Q)\le\sum_{q\in Q}\wt(b_q\setminus X)<M_1 .
\end{equation}

Group the omitted edges of $\cF\setminus\cF^*$ as follows. Set aside
the edges $b_q$, already covered by~\eqref{eq:g-first}. Among the
remaining edges, those assigned to $Q$ split into at most $4T$
classes with distinct right ends in each class. Simply number the
edges assigned to each vertex from $1$ onwards and group equal
numbers. Every such class has total private weight less than $M_1$
by~\eqref{eq:g-star}. In the same way the edges assigned to $X$
split into at most $4T$ classes with distinct left ends in each.

\begin{claim}[Turning a heavy class into two star segments]\label{cl:g-two}
If a class with distinct left ends has total private weight at
least $4M_2$, we can complete a two-level step.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:g-two}]
Color the vertices of $X$ independently red or blue with equal
probability. For each edge $e$ in the class, keep it if $x_e$ is
blue and the parent of $b_{q_e}$ is red. These vertices are distinct
since $e\ne b_{q_e}$ and the two edges already meet at $q_e$.
Each edge is kept with probability $1/4$. Hence for some coloring
the kept family $\mathcal D$ satisfies
$\sum_{e\in\mathcal D}\wt(P_e)\ge M_2$.

In particular $|X|\ge2$ and $i\ge1$. In what follows, $X$ and $w_i$ refer to the level and its weight before deletion. Remove the selected edge
leading to each blue vertex of $X$, leaving its support unchanged.
Each blue vertex was private in its own edge and is now outside
the selected structure. It may still lie in $S_i$, which is allowed
at heights $i+1$ and $i+2$ by~\eqref{eq:age}.
For every $q$ used by $\mathcal D$, select
$b_q$ at height $i+1$ with principal vertex $q$. These edges have
red parents and are disjoint outside $X$.

Now propose $\mathcal D$ at height $i+2$, with $q_e$ as the parent
of $e$. Its new private parts $P_e\cup\{x_e\}$ are disjoint, since
the $P_e$ are disjoint, avoid $X$, and the blue vertices $x_e$ are
distinct. Each edge meets the selected structure only at $q_e$.
Both segments use edges of $\cE_i$, so~\eqref{eq:g-fresh} gives the
required avoidance of earlier supports at both heights.

The new private weight is at least $M_2$. By~\eqref{eq:g-old}
and~\eqref{eq:g-first},
\[
 \wt(U)\le(r+1)w_i+M_1\le g^2 w_i=M_2/(8r^2),
\]
since $g\ge100r^2$. Claim~\ref{cl:g-sample} completes the step.
Both new supports are empty.
\end{proof}

We may now assume that every class with distinct left ends has
private weight less than $4M_2$. Use $\cF^*$ as the proposed segment
at height $i+1$ with support $\cF$. Since $r\ge3$, each private part
is nonempty. The sum of their weights satisfies
\[
 P_*=\sum_{e\in\cF^*}\wt(P_e)
 \ge\frac{Dw_i}{100r}\ge16r^2M_1.
\]
In particular $P_*\ge M_1$ and, by~\eqref{eq:g-first},
$\wt(U)\le(r+1)w_i+M_1\le 2M_1\le P_* /(8r^2)$.
Claim~\ref{cl:g-sample} supplies the selected edges and gives
$P_*\le8r^2w_{i+1}$.

It remains to bound the whole support. The edges $b_q$ cover $Q$,
and their weight outside $X$ was bounded in~\eqref{eq:g-first}.
The classes with distinct right ends contribute at most $4TM_1$, and those with distinct left ends contribute at most $16TM_2$. Including the edges $b_q$, the extra weight beyond $P_*$ is at most $(4T+1)M_1+16TM_2\le4(8T+1)M_2$. Since $2^{k-1}\ge k$ and $g\ge100r^2$, we have $g^k\ge g^2 2^{k-2}\ge 5000r^4 k\ge 8T+1$. Consequently
\begin{align*}
 \wt(S_{i+1})
 &\le P_*+g^k\cdot32r^2g^2 w_i\\
 &\le (8r^2+32r^2g^{k+1})w_{i+1}
 \le g^{2k}w_{i+1},
\end{align*}
where $g w_i\le w_{i+1}$, $40r^2\le g$ and $k+2\le2k$.
This proves~\eqref{eq:g-inv} at the new height.
\end{proof}

\section{The linear factor and the first odd length}\label{sec:sharp}
The linear dependence on $m$ in Corollary~\ref{cor:odd} is necessary for an estimate uniform in $m,n$, even along sequences with $m=o(\log n)$. To see this, fix $r$ and take a maximal linear $r$-graph $J$ on $N=2m(r-1)$ vertices. Each $r$-set contains a pair covered by an edge of $J$, or we could add it. Counting these pairs gives
\[
 e(J)\binom r2\binom{N-2}{r-2}\ge\binom Nr,\qquad
 e(J)\ge\frac{\binom N2}{\binom r2^2}.
\]
Each component in a disjoint union of copies of $J$ has too few vertices for $C_{2m+1}^r$. Taking $\lfloor n/N\rfloor\ge n/(2N)$ copies for $n\ge N$ and adding isolated vertices gives $\exL(n,C_{2m+1}^r)=\Omega_r(mn)$.

For any positive $f(m)=o(m)$ take $n=\lceil(m/f(m))^{m/2}\rceil$. Then $(\log n)/m\to\infty$ and $n^{1/m}\le2^{1/m}\sqrt{m/f(m)}$. Thus the ratio of our lower bound to $f(m)n^{1+1/m}$ grows at least as fast as a constant times $\sqrt{m/f(m)}$, which tends to infinity. This argument leaves the exponent for fixed $m$ open in general.

The additive unit in Corollary~\ref{cor:questions} is also needed for the odd lengths. Erd\H{o}s, Frankl, and R\"odl~\cite[Section~5]{EFR} constructed triangle-free linear $r$-graphs with $n^{2-o(1)}$ edges. For fixed $r,k$ their average degree is $n^{1-o(1)}$, so $R_{C_r}=2$ for large $n$. A first odd length below five would require a linear triangle.

\end{document}